\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The endpoint constant for an extremal iid sum inequality},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfkeywords={Extremal probability, iid inequalities, endpoint asymptotics, multinacci numbers}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Prob}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\title[The endpoint constant for an extremal iid sum inequality]{The endpoint constant for an extremal iid sum inequality}
\author{Peiwei Wu}
\author{Qian Peng}
\thanks{Qian Peng is the corresponding author.}
\date{29 November 2026}
\subjclass[2020]{60E15}
\keywords{Extremal probability, iid linear inequalities, optimal discrete distributions, multinacci numbers}
\begin{document}
\begin{abstract}
Let $S_2(c)$ be the supremum of $\Prob(X+Y<cZ)$ over all common laws
of three independent nonnegative random variables. As $c$ approaches
$2$ from below, we prove
\[
  \frac{\log(1/(2-c))}{\log c}\left(\frac23-S_2(c)\right)
  \longrightarrow \frac49 .
\]
Counting losses in geometric bands below a quantile gives the upper
bound for arbitrary laws. A finite ladder with optimized masses gives
the matching first-order lower bound. At the $m$th multinacci threshold
$c_m$, splitting each ladder site into two points raises the lower
bound above $2/3-4/(9m)$ by at least a positive constant times
$\log(m)/m^2$ for all sufficiently large $m$. At the comparison level
set by our upper bound at $c_m$, the band estimate reaches
$\Theta(\sqrt{m\log m})$ consecutive thresholds, and this order is
optimal within the method. The main results are formalized in Lean~4.
\end{abstract}
\maketitle

\section{The extremal probability}
Let $X,Y,Z$ be independent with common Borel probability law $\mu$ on
$[0,\infty)$. For $1<c<2$ write
\[
 P_c(\mu)=\Prob(X+Y<cZ),\qquad S_2(c)=\sup_\mu P_c(\mu),
 \qquad L(c)=\frac{\log(1/(2-c))}{\log c}.
\]
If a smallest observation is chosen as the target, the other two sum
to at least twice its value. Exchangeability therefore gives
$S_2(c)\le 2/3$. How quickly can the best law close this gap as $c$
approaches $2$?

Bellec and Fritz~\cite{bf} studied this family of iid linear
inequalities. For the two-summand function $S_2$, Zaytsev and
Bellec~\cite[\S\S6.1, 7.1.3]{zb} certified eighteen discontinuities,
constructed finite ladders, and asked whether the discontinuities are
infinite in number. Earlier estimates~\cite{wp} bounded the liminf and
limsup of $L(c)(2/3-S_2(c))$ below by $1/3$ and above by $1/2$,
respectively. We determine the limit.

\begin{theorem}\label{th:limit}
For the supremum over all Borel probability laws on $[0,\infty)$,
\[
 \lim_{c\uparrow2}L(c)\bigl(2/3-S_2(c)\bigr)=\frac49.
\]
\end{theorem}

\paragraph{Proof idea.}
To bound the gap from $2/3$, we count triples for which the middle
observation also loses. Grouping observations into geometric bands
below a quantile gives a lower bound on this extra loss in terms of
the band masses. A Cauchy--Schwarz estimate and the integral
$\int_0^1\sqrt{u}\,du=2/3$ give the constant $4/9$ in the upper
bound for $S_2$. In the opposite direction, optimizing the weights
on a finite ladder gives a scalar recursion, and its first-order
asymptotic yields the matching constant.

For $m\ge2$ let $c_m$ be the solution in $(1,2)$ of
$(2-c_m)c_m^m=1$. Equivalently, $\sum_{j=1}^m c_m^{-j}=1$.
This sum decreases strictly in its argument and increases in $m$.
Consequently $c_m$ is unique and $c_m\uparrow2$.
These multinacci coefficients are the ordinary ladder thresholds
of~\cite[\S6.1.7]{zb}. They satisfy $L(c_m)=m$.

\begin{theorem}\label{th:corr}
For all sufficiently large integers $m$,
\[
 S_2(c_m)\ \ge\ \frac23-\frac{4}{9m}
            +\frac{\log(m-3)}{1000m^2}.
\]
\end{theorem}

Sections~\ref{sec:band} and~\ref{sec:ladder} prove the endpoint
limit. The construction in Section~\ref{sec:split} proves
Theorem~\ref{th:corr} and yields a lower bound on the size of a finite
block that improves on $S_2(c_m)$ (Section~\ref{sec:blocks}).
Section~\ref{sec:reach} determines how far the band estimate extends
to the right of $c_m$ at the comparison level used for the endpoint
bound.

\section{A uniform upper bound from quantile bands}\label{sec:band}
For a sample of three values let $J$ count the target
positions for which the other two values sum to less than $c$ times
the target. Then $2-J$ counts the losses in excess of the one forced
by the smallest observation. Exchangeability gives
$\EE(2-J)=3(2/3-P_c(\mu))$.

We first recall a bound from~\cite{wp}. If $1<e<2$, then
\begin{equation}\label{eq:rough}
 2/3-S_2(e)\ge\frac1{3\lceil L(e)\rceil}.
\end{equation}
Indeed, put $h=\lceil L(e)\rceil$, $u_0=0$, and
$u_{i+1}=(1+u_i)/e$. As $u_i=(1-e^{-i})/(e-1)$, $h$ is the first
index with $u_h\ge1$.
For an atomless law, condition on the maximum $z$ and its index.
In their original coordinate order the other two draws are independent
with law truncated below $z$. Divide $[0,z]$ at the $h-1$ interior
cutoffs $u_i z$. If the two draws $x\le y$ are in the same interval,
then $ey\le e u_{i+1}z=(1+u_i)z\le x+z$, and the middle target loses.
The conditional probability of a shared interval is at least $1/h$,
by Cauchy--Schwarz applied to the interval probabilities. This proves
\eqref{eq:rough} for atomless laws. Adding independent uniform noise on
$[0,\delta]$ to each draw makes any law atomless. Under the coupling
$X\mapsto X+\delta U$ with $U$ uniform on $[0,1]$, every strict win
persists for all sufficiently small $\delta$. Fatou's lemma transfers
the estimate back to the original law.

\begin{proposition}\label{prop:band}
Suppose $r>1$ is real and $d,K$ are positive integers such that
$r(1+r^{-d})\le c<2$ and $r^{-(K+d)}\le 2-c$. Then
\begin{equation}\label{eq:band}
 S_2(c)\le \frac23-\frac4{9(\sqrt K+4\sqrt d)^2}.
\end{equation}
\end{proposition}
\begin{proof}
Take $\mu$ atomless, write $H=2/3-P_c(\mu)>0$ and set $s=2-c$.
If $dH\ge1$ the inequality follows immediately.
Otherwise let $\varepsilon=(dH)^{1/3}$, and choose $z>0$ with
$\mu([0,z])=1-\varepsilon$. For $i\ge0$ put
\[
 t_i=1-r^{-i},\qquad T_i=\mu([t_i z,\infty)),\qquad a_i=T_i-T_{i+1}.
\]
Here $T_0=1$ and $T_i\ge\varepsilon$. Since
\[
 t_i+t_{i+d}-ct_{i+1}
   =s+r^{-i}(c/r-1-r^{-d})\ge0,
\]
a triple with two values in $[t_i z,t_{i+1}z)$ and the third at least
$t_{i+d}z$ loses at its middle target. The third value is outside the
$i$th band, so the events for different $i$ are disjoint. The event for
band $i$ has probability $3a_i^2T_{i+d}$. Dividing the resulting bound
on $\EE(2-J)$ by three gives, for every $n$,
\begin{equation}\label{eq:disjoint}
 H\ge\sum_{i<n}a_i^2 T_{i+d}\ge\varepsilon\sum_{i<n}a_i^2.
\end{equation}
All unqualified band sums start at $i=0$.

The interval $[t_K z,z]$ has mass $q=T_K-\varepsilon$. If $q>0$,
condition all three draws to lie there and rescale each as
$U=(X/z-1+\eta)/\eta$, with $\eta=r^{-K}$. A win implies
\[
 U_1+U_2<cU_3-s(1-\eta)/\eta
       \le (2-s/\eta)U_3\le (2-r^{-d})U_3 .
\]
The first weak inequality uses $U_3\le1$, and the second uses
$r^{-(K+d)}\le s$. For $e=2-r^{-d}$ we have $e>r$ since
$r+r^{1-d}<2$ and $r>1$. Thus $L(e)=d\log r/\log e\le d$.
By \eqref{eq:rough} and nonnegativity of $2-J$ off this event,
\begin{equation}\label{eq:tail}
 q^3\le 3(d+1)H\le6dH .
\end{equation}
This also holds when $q=0$.

We estimate the difference produced by the shift of $d$ indices.
The square-root difference formula, $2uv\le u^2+v^2$, and
\eqref{eq:disjoint} give
\begin{align*}
 \sum_{i<K}a_i(\sqrt{T_i}-\sqrt{T_{i+d}})
 &\le \frac1{2\sqrt\varepsilon}
       \sum_{j=0}^{d-1}\sum_{i<K}a_i a_{i+j} \\
 &\le \frac d{2\sqrt\varepsilon}\sum_{i<K+d} a_i^2
 \le \frac{dH}{2\varepsilon^{3/2}}.
\end{align*}
By Cauchy--Schwarz, $\sum_{i<K}a_i\sqrt{T_{i+d}}\le\sqrt{KH}$.
Using upper sums for the integral of $\sqrt t$ yields
\[
 \tfrac23(1-T_K^{3/2})=\int_{T_K}^1\sqrt t\,dt
 \le\sum_{i<K}a_i\sqrt{T_i}\le\sqrt{KH}+\tfrac12\sqrt{dH}.
\]
By \eqref{eq:tail}, $T_K\le(1+6^{1/3})(dH)^{1/3}$.
Since $(2/3)(1+6^{1/3})^{3/2}+1/2<4$, we get
$2/3\le(\sqrt K+4\sqrt d)\sqrt H$. Smoothing as above and taking
the supremum over $\mu$ proves \eqref{eq:band}.
\end{proof}

\begin{corollary}\label{cor:explicit}
For $m\ge32$ set $D_m=1+\log(4m)/\log(3/2)$. Then
\[
 S_2(c_m)\le C_m:=\frac23-
       \frac4{9(\sqrt{m+2}+4\sqrt{D_m})^2}.
\]
\end{corollary}
\begin{proof}
Take $r=2-1/m$, $d=\lceil\log(4m)/\log(3/2)\rceil$ and $K=m+2-d$.
Since $(3/2)^m\ge4m$ for $m\ge32$, we have $1\le d\le m$,
$r^{-d}\le1/(4m)$, and $2-c_m=c_m^{-m}<(3/2)^{-m}\le1/(4m)$.
Here $c_m\ge c_2=(1+\sqrt5)/2>3/2$. Thus
$r(1+r^{-d})\le2-1/(2m)\le c_m$.
Bernoulli's inequality gives $(r/2)^m\ge1/2$. Since $r^2\ge2$,
$r^{K+d}=r^{m+2}\ge2^m\ge c_m^m$. Apply
Proposition~\ref{prop:band} using $K\le m+2$ and $d\le D_m$.
\end{proof}

\section{The finite ladder and the matching bound}\label{sec:ladder}
We use the ladder pattern of Zaytsev and Bellec~\cite[\S6.1.7]{zb}.
Give $N$ ordered sites masses $p_1,\ldots,p_N$, and draw the site
indices $i,j,k$ independently. A \emph{rank win} occurs if at least
one input index is smaller than the target index, that is,
$\min(i,j)<k$. Write $P_N$ for the maximum probability of a rank win
over the closed simplex of masses. With
$T_k=\sum_{j=k}^N p_j$, the objective is $\sum_{k=1}^N p_k(1-T_k^2)$.
For increasing positive sites and $c<2$, a weak win
$y_i+y_j\le cy_k$ is a rank win.

Conversely, suppose $1<e<2$ and $(2-e)e^N\le1$. Take
$y_k=\sum_{j=1}^k e^{-j}$ for $1\le k\le N$. Then $y_N\le1$,
$e y_1=1$, and $1+y_{k-1}=e y_k$ for $k\ge2$.
Every pair satisfies $y_i\le e y_k$, and every rank win satisfies
$y_i+y_j\le e y_k$. Subtracting the same positive number less than
$y_1$ from all sites makes every designated triple comparison strict,
because its two sides decrease by $2$ and $e$ times that number,
respectively. In particular,
\begin{equation}\label{eq:ranklower}
 S_2(c_m)\ge P_m.
\end{equation}

\begin{lemma}\label{lem:rec}
Put $x_N=2-3P_N$ and $t_N=\sqrt{1+x_N}$. Then $x_1=2$,
$x_N>0$, and
\begin{align}
 x_{N+1}&=\frac{2x_N}{t_N(1+t_N)},\label{eq:step}\\
 \frac1{x_{N+1}}-\frac1{x_N}
  &=\frac{t_N+2}{2(t_N+1)}
   =\frac34-\frac{x_N}{4(1+t_N)^2}.\label{eq:inverse}
\end{align}
In particular, $Nx_N\longrightarrow 4/3$.
\end{lemma}
\begin{proof}
Separate the smallest site of an $(N+1)$-site law, leaving mass $b$
above it. When the target lies above the smallest site and at least one
input lies at that site, the triple wins. Triples wholly above it
contribute at most $b^3P_N$, with equality at the optimal conditional law.
Thus $P_1=0$ and
$P_{N+1}=\max_{0\le b\le1}\{b-(1-P_N)b^3\}$.
Given $x_N>0$, differentiation yields the unique maximizer
$b=1/t_N$ and $P_{N+1}=2/(3t_N)$. This gives positivity and
\eqref{eq:step} by induction, and rearrangement gives \eqref{eq:inverse}.
The reciprocal increments lie between $1/2$ and $3/4$, so $x_N\to0$.
Their limit is $3/4$. Taking arithmetic means proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:limit}]
At $c=c_m$, Corollary~\ref{cor:explicit} and $D_m=O(\log m)$ give
\[
  \liminf_{m\to\infty} m\bigl(2/3-S_2(c_m)\bigr)\ge 4/9 .
\]
Equation~\eqref{eq:ranklower} and Lemma~\ref{lem:rec} give the matching
upper limit. For $c_m\le c\le c_{m+1}$, the first $m$ terms of
$\sum_{j\ge1}c^{-j}$ sum to at most one, and the first $m+1$ terms
sum to at least one. Hence $m\le L(c)\le m+1$. Monotonicity of $S_2$
squeezes the product between $m(2/3-S_2(c_{m+1}))$ and
$(m+1)(2/3-S_2(c_m))$. Both tend to $4/9$.
\end{proof}

\section{Splitting each site into two points}\label{sec:split}
The rank model assigns zero probability of success to triples sampled
from a single site. We use two nearby points at each site to recover
part of this loss while preserving every rank win. The amount
recovered depends on the cubic sum of the optimal masses.

\begin{lemma}\label{lem:cubic}
There are maximizing masses $p_1,\ldots,p_N$ for $P_N$ with
\[
 \sum_{i=1}^N p_i^3\ge \tfrac18 x_N^2 U_N,\qquad
 U_N=\sum_{k=1}^N x_k\ge\log(N+1).
\]
\end{lemma}
\begin{proof}
At stage $j\ge2$ of the recursion in Lemma~\ref{lem:rec}, the
previous sites retain the fraction $b_j=1/t_{j-1}$ and the newly
inserted smallest site receives $a_j=1-b_j=x_j/2$. The latter formula
also holds for the initial site, with $a_1=1$. Numbering sites by the
stage of insertion, their masses are $a_k\prod_{j=k+1}^N b_j$.
By \eqref{eq:step}, the inequality $b_j^3\ge(x_j/x_{j-1})^2$
is equivalent to $(1+t_{j-1})^2\ge4t_{j-1}$. Multiplying these
inequalities bounds the cube of the $k$th mass below by
$x_N^2 x_k/8$. Finally \eqref{eq:inverse} implies
$1/x_k\le1/2+3(k-1)/4\le k$. Summing $x_k\ge1/k$ yields the claim.
\end{proof}

\begin{proposition}\label{prop:split}
With $N=m-4$, for all sufficiently large $m$,
\begin{equation}\label{eq:split}
 S_2(c_m)\ge P_N+\tfrac3{64}x_N^2 U_N .
\end{equation}
\end{proposition}
\begin{proof}
Put $c=c_m$, $s=2-c$, $e=2-8s$, and $a=1-2s$.
For large $m$ we have $0<a<1$, $1<e<ca$ and $c^4\ge8$. Hence
$(2-e)e^N\le8s c^{m-4}=8/c^4\le1$.
Use the $N$ sites realizing the weak rank comparisons at $e$ from
Section~\ref{sec:ladder}, with maximizing masses $p_i$. Conditional on site $y_i$,
give each of $ay_i$ and $y_i$ probability $1/2$, independently for
each draw. Every coarse rank win survives strictly, since its perturbed
input sum is at most $ey_k<cay_k$. When all three sites coincide,
a high target with at least one low input wins, as $1+a=2-2s<c$.
The conditional success probability of these events is $3/8$.
Their coarse indices coincide, so they are disjoint from the rank wins.
We have $S_2(c_m)\ge P_N+(3/8)\sum_i p_i^3$. Apply Lemma~\ref{lem:cubic}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:corr}]
By \eqref{eq:inverse} and $1+t_k\ge2$,
\[
 \tfrac12+\tfrac34(N-1)-U_N/16
 \le 1/x_N \le \tfrac34 N.
\]
For $N=m-4$, this implies
$0\le 3m/4-1/x_N\le 4+U_N/16$. Because $4/(3m)\le x_N$,
\[
 0\le x_N-\frac4{3m}
     =x_N\frac4{3m}\left(\frac{3m}4-\frac1{x_N}\right)
     \le x_N^2(4+U_N/16).
\]
In \eqref{eq:split} substitute $P_N=2/3-x_N/3$. The result is
\[
 S_2(c_m)-\frac23+\frac4{9m}
 \ge x_N^2\left(\frac5{192}U_N-\frac43\right).
\]
Now $U_N\ge\log(m-3)$ and $x_N\ge1/m$. For large $m$ the
parentheses exceed $\log(m-3)/1000$, as required.
\end{proof}

\section{A lower bound on the size of an improving block}\label{sec:blocks}
Let $\nu$ be a probability law on $\ell$ positive sites. For independent
$X,Y,Z$ with law $\nu$, define
\[
 B_c(\nu)=\Prob(X+Y\le cZ),\qquad Q_c(\nu)=\Prob(X\le cZ).
\]
For $r\ge0$ the weak block score is
\[
 W_c(\nu,r)=\frac{B_c(\nu)+2rQ_c(\nu)+r^2}{1+3r+3r^2}.
\]
To see the role of this expression, assign a lower-scale copy relative
mass $r$ against an upper block of mass one. At a coefficient just
above $c$, all the weak comparisons of a finite block become strict.
If the target lies in the upper block, the terms in the numerator
count guaranteed wins with zero, one, or two lower inputs. The
denominator $(1+r)^3-r^3$ removes triples wholly in the lower copy,
where the construction repeats. We call a block improving at $c$
when $W_c(\nu,r)>S_2(c)$.

Independently of the placement of the sites, $B_c(\nu)\le P_\ell$
by rank order, and $Q_c(\nu)\le1$. Thus
\begin{equation}\label{eq:ceiling}
 W_c(\nu,r)\le H_\ell,\qquad
 H_\ell=\sup_{v\ge0}\frac{P_\ell+2v+v^2}{1+3v+3v^2}.
\end{equation}
The complete weak rank pattern on $m$ sites realizes this upper
bound at $c_m$ after taking the supremum over $r$, since every pair
comparison holds there. The next theorem shows that $S_2(c_m)$
exceeds this benchmark even when a fixed number of sites is added to
the block and $m$ is sufficiently large.

\begin{theorem}\label{th:labels}
For every fixed integer $k\ge0$, $S_2(c_m)> H_{m+k}$ for all
sufficiently large $m$. More quantitatively, for all sufficiently large
$m$, every improving block at $c_m$ has size
\[
 \ell>m-7+\tfrac9{64}\log(m-3).
\]
\end{theorem}
\begin{proof}
For large $j$, $x_j\le1/2$. The excess over $P_j$ of the fraction in
\eqref{eq:ceiling} has numerator $x_jv-(1-x_j)v^2$ and
denominator $1+3v+3v^2$. Bounding the positive part by the maximum
of the numerator yields $0\le H_j-P_j\le x_j^2/[4(1-x_j)]\le x_j^2$.
Equation~\eqref{eq:inverse} gives $x_i-x_{i+1}\le x_i^2$.
Since the $x_i$ decrease, for $j\ge N=m-4$ we obtain
\[
 H_j\le P_N+\bigl(1+(j-N)/3\bigr)x_N^2.
\]
For $j<N$ use $H_j\le H_N$, by monotonicity of $P_j$.
By Proposition~\ref{prop:split} the gain above $P_N$, divided by
$x_N^2$, is at least $(3/64)U_N\ge(3/64)\log(m-3)$. This proves
$S_2(c_m)>H_{m+k}$ for fixed $k$ and large $m$. If $\ell$ is the
size of an improving block, then $\ell>N$ for large $m$, and
\[
 (3/64)\log(m-3)<1+(\ell-N)/3.
\]
Rearrangement proves the stated bound.
\end{proof}

The strict event in the definition of $S_2$ gives left continuity.
By monotone convergence, for each law the score at $c$ is the supremum
of its scores at $d<c$. The suprema over $d$ and over the law commute.
A jump at $c_m$
thus requires $S_2(c_m+)>S_2(c_m)$. Theorem~\ref{th:labels} excludes
a growing range of block sizes as witnesses of this strict inequality.

\section{Reach of the band estimate}\label{sec:reach}
Corollary~\ref{cor:explicit} bounds $S_2(c_m)$ by $C_m$. We now ask
how far one application of Proposition~\ref{prop:band} can keep the
upper bound at or below this same comparison level. The first result
gives a smaller bound on an explicit interval. We then estimate the
largest offset among later multinacci thresholds that this choice of
comparison level allows.

\begin{corollary}\label{cor:interval}
For $m\ge32$ let $d_m=\lceil\log(4m)/\log(3/2)\rceil$ and set
\[
 B_m=\frac23-\frac4{9(\sqrt{m+2}+4\sqrt{d_m})^2}.
\]
Then $B_m<C_m$, and $S_2(x)\le B_m$ throughout
$[c_m,2-(2-c_m)/(4m)]$.
\end{corollary}
\begin{proof}
Keep $r=2-1/m$ from Corollary~\ref{cor:explicit} and take $K=m+2$.
We have $r(1+r^{-d_m})\le c_m$ and
$r^{-(K+d_m)}\le(2-c_m)/(4m)$. Proposition~\ref{prop:band}
applies on the stated interval, and $d_m<D_m$ gives $B_m<C_m$.
\end{proof}

\begin{proposition}\label{prop:range}
Let $m\ge32$ and let $j\ge0$ be an integer. If $4j^2\le m d_m$, then
\[
 S_2(x)\le B_m\quad(c_m\le x\le2-2^{-(m+j)}),\qquad
 S_2(c_{m+j}+)\le B_m .
\]
Conversely, if Proposition~\ref{prop:band}
applies at $c_{m+j}$ with a bound at most $C_m$, then
\[
 j<2+8\sqrt{(m+2)D_m}+16D_m .
\]
The largest offset $j$ attainable at this level has order
$\sqrt{m\log m}$, even if the bound is evaluated at a larger
coefficient and transferred to $c_{m+j}$ by monotonicity.
\end{proposition}
\begin{proof}
Write $d=d_m$ and take $r=2-1/m$, $e=\lceil3d/4\rceil$ and
$K=m+2+j$. Since $8\le d\le m$, we have $e\le7d/8\le(15/16)^2d$.
Also $r\ge7/4$ and $r^3\ge(3/2)^4$, whence $r^e\ge(3/2)^d\ge4m$.
It follows that $r(1+r^{-e})\le2-1/(2m)\le c_m$. Using $j\le m$
and the estimates $(r/2)^m\ge1/2$ and $r^{m+2}\ge2^m$ from
Corollary~\ref{cor:explicit}, we obtain $r^{K+e}\ge2^{m+j}$.
The choice of $j$ gives
\[
 \sqrt K-\sqrt{m+2}\le\frac{j}{2\sqrt{m+2}}\le\frac{\sqrt d}{4},
 \qquad 4\sqrt e\le\frac{15}{4}\sqrt d .
\]
The resulting bound in Proposition~\ref{prop:band} is at most $B_m$.
Since $2-c_{m+j}=c_{m+j}^{-(m+j)}>2^{-(m+j)}$, the interval
contains a right neighborhood of $c_{m+j}$.

For the converse, take any admissible parameters $r,K,e$ at
$u=c_{m+j}$. The width condition gives $r^{K+e}\ge u^{m+j}$,
and the other condition gives $r<u$. Hence $m+j<K+e$.
A bound at most $C_m$ requires
$\sqrt K+4\sqrt e\le\sqrt{m+2}+4\sqrt{D_m}$. Squaring and using
$K+e\le(\sqrt K+4\sqrt e)^2$ proves the displayed upper bound.
If the estimate is taken at $v\in[c_n,2)$ with $n=m+j$, then $r<v<2$
and $r^{K+e}\ge(2-v)^{-1}\ge c_n^n$. Corollary~\ref{cor:explicit}
gives $c_n^n\ge(2-1/n)^n\ge2^{n-1}$, so $n\le K+e$ by integrality.
This yields the same upper bound with a weak inequality. The order
claim follows since $d_m$ and $D_m$ are both asymptotic to
$\log m/\log(3/2)$.
\end{proof}

These bounds quantify how far the band argument extends from its
starting threshold. The exact second-order endpoint asymptotic and
the existence of infinitely many discontinuities for the unrestricted
function remain open.

\section*{Formal verification and reproducibility}
The Lean~4 development formalizes the endpoint limit, the logarithmic
lower correction, the support-size bounds, and the estimates for the
reach of the band argument. The theorem index
\texttt{EndpointAsymptotics.lean} identifies the corresponding
declarations. In the formal rank recursion, the index counts one
fewer than the number of sites. The pinned source, build instructions,
and axiom checks are available in the
\href{https://github.com/PEIWEIWU-AYS/one-scale-iid-probability-jumps-golden-ratio/releases/tag/endpoint-v1.1.0}{version 1.1.0 release}
and its
\href{https://doi.org/10.5281/zenodo.24614357}{Zenodo archive}.
The accompanying \texttt{anc/ladder\_values.py} evaluates the rank
recursion numerically using the Python standard library.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng are responsible for the mathematical claims
and the manuscript. OpenAI Codex assisted with developing the
mathematical arguments, writing and checking the Lean~4
formalization, and drafting and revising the text.

\end{document}